\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\CH}{\operatorname{CH}}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\inv}{\mathcal I}
\newcommand{\prp}{\mathcal P}
\newcommand{\AltG}{\mathfrak A}
\title[Integral tensors and finite descent]{Integral tensor generation for permutation groups, cyclic descent and Tate classes on rational surfaces}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral tensor generation for permutation groups, cyclic descent and Tate classes on rational surfaces}}
\begin{document}
\begin{abstract}
We give a fixed-set criterion for generating permutation invariants by
products and contractions over a local ring. The test uses only lengths
up to the size of the set. Without contractions, bounded generation
holds exactly when the effective group order is a unit.
For the regular lattice of a cyclic group of prime order $p$ we compute
the quotient by proper products in lengths $m>p$. It is elementary
abelian, of rank polynomial in $m$ of degree $p-2$. For odd $p$ its
leading term in the binomial basis has coefficient $2^{p-3}$.
Blowups of the plane realize this obstruction and arbitrarily large
gaps between rational and integral contraction lengths, despite
integral Tate surjectivity on all powers. We also give a weighted
zero-sum bound for glued pairs of weight lines.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\tableofcontents

\section{Introduction}
A correspondence may serve two different purposes in a construction
of algebraic classes. One may copy it to a subset of the factors
of a product, or use a pair of its indices in an intersection and
pushforward. We ask how the second operation changes the least
number of factors one needs at the outset. A blowup of the plane
at a single closed point already distinguishes bounded generation
by the two operations from generation by disjoint products alone.

The nonmodular degree bound of Fleischmann \cite{fleisch} applies over
commutative rings when the group order is invertible. Richman
\cite{rich} showed that modular generating degrees on increasing
numbers of copies can grow at least linearly. Here the obstruction
is measured in one specific multidegree, with degree one in
\emph{every} copy. We compute its elementary divisors in the
prime cyclic regular case. We treat contractions by adapting the
fixed-point and injective-count arguments of modular Lov\'asz
theory, as in Faben and Jerrum
\cite[Theorem~3.4, Lemma~3.10 and Section~4]{FJ},
Bulatov and Kazeminia \cite[Lemmas~3.4 and~3.6]{BK} and
Kazeminia and Bulatov \cite[Sections~2--4]{KB}. In particular
\cite[Lemma~3.6]{BK} gives the modular counting test for
isomorphism of marked relational structures with no automorphism
of order $p$. In the permutation
problem the test takes the form of an extension condition on
all fixed sets, with all colors inherited from the original action.

For comparison, Pineda Montoya \cite{cycles} studies tensor production
from cycle lists and the recognition of the groups they fix.
Pineda Montoya and Men\dj u\v{s}i\'c study symplectic invariant
lattices with arbitrary elementary divisors \cite[Section~7]{symplectic}
and precision loss for elliptic Tate tensors \cite{precision}.
Our main groups here are finite permutation groups. The invariant
modules have an integral orbit basis, so reduction of the invariants
is exact, while reduction of their generating diagrams can lose rank.
Ercan \cite{ercan} obtains a multiplier exponential in the number of
factors for integral Hodge classes assuming rational Hodge on all
powers. Even when all classes are already algebraic, the lengths
needed to generate them integrally by prescribed operations remain
a separate issue.

\subsection{Notation}
For a finite free module $V$ over a commutative ring $R$ with an action of a group $G$,
write $\inv(A)=(\bigotimes_{i\in A}V)^G$ for a finite set of
labelled positions $A$. We also allow a specified module in each
position. Multiplication on disjoint sets means external product
followed by permutation into the given order. Write $\prp(A)$ for
the sum of the products on both parts of every nontrivial
bipartition. This includes all finer partitions. A bound $B$ means
generation by products on disjoint parts of at most $B$ positions.
By induction this is equivalent to $\inv(A)=\prp(A)$ for $|A|>B$,
provided all sublists are included. Use $\inv_m,\prp_m$ for a
repeated module in $m$ positions.

Write $[m]=\{1,\ldots,m\}$. For the permutation results take $R$
to be a nonzero commutative local ring, with residue field $\kappa$
of characteristic $p$ (possibly zero). Examples are $\Z_p$ and
fields. Let $G\leq\operatorname{Sym}(X)$ act effectively on a
nonempty set of size $n$. Use $V=R[X]$, free with orthonormal
basis $(e_x)_{x\in X}$. Then $\inv_0=R$ and $\inv_m$ identifies with
the functions on ordered $m$-tuples constant on $G$-orbits, via
coefficients in the tensor basis.
A contraction pairs two distinct positions using the indicated form,
summing over the common index. Positions may belong to the same
tensor. For a positive integer $b$ let $D_b(m)$ be the module on
$m$ free positions built from all $\inv_j$ with $j\le b$ by tensor
products, permutations, $R$-linear combinations and contractions.
Thus the number of internal indices is unrestricted. The product
version omits contractions, so a product uses disjoint positions.

For each $1\le j\le b$ color each ordered $j$-tuple by its
$G$-orbit in $X^j$. A color is always a color in the original set,
even on a subset. A bijection between subsets \emph{preserves colors}
if it preserves these labels, including on tuples with repetitions.
For a subgroup $P$ put $X^P=\{x:gx=x\text{ for all }g\in P\}$.
For $p=0$ only the identity subgroup is called a $p$-subgroup.

For $p>0$ a $p$-subgroup means a subgroup of order a power of $p$,
including the identity. In a fixed-set test the two subgroups need
not be conjugate.

\subsection{Main results}
\begin{introtheorem}[Fixed sets and contractions]\label{crit}
For $b\ge3$ the following are equivalent.
\begin{enumerate}
\item $D_b(m)=\inv_m$ for every $m$.
\item $D_b(m)=\inv_m$ for $1\le m\le n$.
\item For all $p$-subgroups $P,Q$ of $G$, every color-preserving
bijection $X^P\to X^Q$ is the restriction of an element of $G$.
\end{enumerate}
In particular $\max(3,n)$ positions suffice. Under the equivalent
conditions, for $m\ge1$ there is an $R$-basis of $\inv_m$ consisting
of single diagrams, each using at most
\[
                  m+\sum_{j=1}^{b}(j+1)n^j
\]
input tensors of arity at most $b$.
\end{introtheorem}
\pproof{critproof}

In characteristic zero over a field only the full colored set
needs testing. Nontrivial fixed sets can change the least length
even for an action containing a regular orbit.

\begin{introtheorem}[Products and the first two lengths]\label{prod}
A uniform product bound exists if and only if $|G|$ is a unit in
$R$. When this holds $|G|$ suffices. For a nontrivial action the
following are equivalent:
\begin{enumerate}
\item two positions suffice with contractions,
\item two positions suffice without contractions,
\item $|G|$ is a unit, every orbit has size at most two, and the
distinct nontrivial sign characters on the two-element orbits
are linearly independent over $\mathbb F_2$ in
$\operatorname{Hom}(G,\{\pm1\})$.
\end{enumerate}
One position suffices precisely for the trivial action.
\end{introtheorem}
\pproof{tiny}

For cyclic groups the first general contraction bound is uniform
in the degree of the action.
\begin{introcorollary}[Cyclic actions]\label{cyclic}
For any effective cyclic permutation action over $R$,
\[
                        D_3(m)=\inv_m\qquad(m\ge0).
\]
\end{introcorollary}
\pproof{tiny}

To measure what the third slot achieves, return temporarily to
integer coefficients. In the next result $p$ is a prime, independent
of the preceding local-ring convention.
\begin{introtheorem}[Cyclic descent]\label{cyc}
For $G=C_p$ cyclic of prime order and $V=\Z[G]$ with the left
regular action, in every length $m>p$ one has
\[
 \inv_m/\prp_m\simeq(\Z/p\Z)^{d_p(m)},\qquad
 d_p(m)=\sum_{t=0}^{p-2} a_{p,t}\binom{m-1}{t}.
\]
Here $a_{p,0}=1$. For odd $p$, $a_{p,p-2}=2^{p-3}$. All
coefficients are finite dimensions given in \eqref{support}.
In particular $d_2(m)=1$, $d_3(m)=m$ and
\[
 d_5(m)=1+3(m-1)+6\binom{m-1}{2}+4\binom{m-1}{3}.
\]
\end{introtheorem}
\pproof{cyclicproof}

\subsection{Geometric consequences}
For a smooth projective surface $Y$ over a finite or number field
$k$, let $\bar k$ be an algebraic closure, $G_k=\operatorname{Gal}(\bar k/k)$,
and $\ell$ a prime invertible in $k$. Put
\[
 T_m(Y,\Z_\ell)=\bigoplus_{i=0}^{2m}
 H^{2i}_{\mathrm{\acute et}}(Y_{\bar k}^{\,m},\Z_\ell(i))^{G_k}.
\]
By integral Tate surjectivity we mean surjectivity onto each
summand by the cycle map from $\CH^i(Y^m)\otimes\Z_\ell$. We use
the fixed classes over the indicated base. Over $\Q_\ell$ we extend
scalars. In all examples, cohomology is even and free. Contraction
uses the intersection pairing on the two indicated copies, taking
zero on noncomplementary degrees. Length refers to disjoint tensor
products, permutations, linear combinations and these contractions.
For a subring generated from proper subproducts we also allow
overlapping pullbacks followed by cup product.

\begin{introtheorem}[Geometric interpretation]\label{geo}
Let $k$ be a finite field of characteristic different from $p$,
or a number field. Blow up the plane at a closed point with
cyclic residue extension of degree $p$, obtaining $Y$. On all
powers of $Y$ the integral $p$-adic Tate map is surjective in
all codimensions. On $Y^m$, $m>p$, the additive quotient of the
even twisted invariant cohomology by the subring generated from
proper subproducts has order
\[
                         p^{d_p(m)}
\]
and exponent $p$. It is concentrated in degree two per position.
Allowing contractions by the intersection pairing, blocks of at
most three positions suffice on all powers. Three is necessary.
\end{introtheorem}
\pproof{geometry}

The next family shows that there is no absolute replacement for
the cyclic ternary bound. Write $\AltG_s$ for the alternating
group on $s$ letters, and $C_p$ for the cyclic group of order $p$.
\begin{introtheorem}[Arbitrarily large change of length]\label{gap}
Let $s\ge5$, $p$ prime, $G=\AltG_s\times C_p$ and
$X=\{1,\ldots,s\}\amalg G$, with the natural action through the
first projection and the regular left action, respectively.
The least length with contractions is
\[
             3\text{ over }\Q,\qquad s-1\text{ over }\Z_p .
\]
There is a smooth rational surface over a number field with these
same bounds on its powers, for the Tate tensors over $\Q_p$ and
$\Z_p$ respectively. Integral Tate holds on all its powers, over
all finite extensions, at every coefficient prime.
\end{introtheorem}
\pproof{surfaces}

\subsection{Weight lattices}
The positive product bound in the unit-order case also applies
after a first stage of integral weight decomposition. Here
saturation means intersection of a fraction-field subspace with
the given free lattice. In a plane, splitting means splitting
of the lattice as the sum of its intersections with the two
weight lines. In a family of such lattices we allow all finite
lists and all their sublists.
\begin{introtheorem}[Integral weight lattices]\label{blocks}
Let $R$ be a discrete valuation ring. Consider tensor products of
finite free lattices which are direct sums of lines and planes. Over the
fraction field suppose the lines are homogeneous for a grading by
a free abelian group and each plane splits into two homogeneous
lines. The weights range over a fixed finite set. Suppose the
non-split planes can be ordered internally so that the distinct oriented differences of their two weights are linearly independent over $\Z$. Then the
saturated weight-zero lattices are generated on blocks of size
at most the weighted constant in \eqref{bound}. This bound is
independent of the elementary divisors. When all non-split planes
have weights $(0,1)$ or $(-1,0)$ and the other lines have weights
in $\{0,1,-1\}$, four positions suffice and can be necessary.

If a finite group $J$ of unit order in $R$ acts on each weight-zero
lattice by $R$-linear maps compatibly with disjoint products, passing to its fixed
lattices multiplies the bound by at most $|J|$.
\end{introtheorem}
\pproof{weightsec}

\section{Proof strategy and dependencies}
The first diagram treats generation and the geometric examples.
The second diagram records the support calculation and the two
additional integral constructions. In both, arrows run from
inputs to conclusions. Dashed boxes indicate external results
or methods. Shaded boxes give conclusions, and other boxes
are intermediate steps.
\tikzset{dep/.style={draw,rounded corners,align=center,font=\small,
 text width=37mm,inner sep=4pt,minimum height=12mm},
 ext/.style={dep,draw=citeblue,dashed},res/.style={dep,thick,fill=black!6},
 arr/.style={-{Stealth[length=1.7mm]}}}
\begin{center}
\begin{tikzpicture}[node distance=6mm and 9mm]
\node[ext] (a) {Modular counts\\\cite{FJ,BK,KB}};
\node[dep,right=of a] (b) {Pinned sums\\Lemma~\ref{pinned}};
\node[ext,right=of b] (c) {Noether bound\\\cite{fleisch}};
\node[res,below=of b] (d) {Fixed sets\\Theorem~\ref{crit}};
\node[res,below=of a] (e) {Cyclic actions\\Corollary~\ref{cyclic}};
\node[res,below=of c] (f) {Product lengths\\Theorem~\ref{prod}};
\node[res,below=of e] (g) {Cyclic blowup\\Theorem~\ref{geo}};
\node[dep,below=of d] (h) {Plane blowups\\\S\ref{geometry}, \cite{pbc}};
\node[res,below=of f] (i) {Length gap\\Theorem~\ref{gap}};
\node[dep,below=of g] (j) {Cyclic quotient\\Theorem~\ref{cyc}};
\draw[arr](a)--(d);\draw[arr](b)--(d);\draw[arr](d)--(e);
\draw[arr](c)--(f);\draw[arr](h)--(g);\draw[arr](h)--(i);
\draw[arr](d)--(i);\draw[arr](f)--(i);\draw[arr](e)--(g);
\draw[arr](j)--(g);
\end{tikzpicture}

\medskip
\begin{tikzpicture}[node distance=5mm and 9mm]
\node[dep] (a) {Subset norms\\Lemma~\ref{exactexp}};
\node[dep,right=of a] (b) {Ordered brackets\\and minimal sums};
\node[dep,right=of b] (c) {Duality and\\auxiliary labels};
\node[dep,below=of a] (d) {Exact supports and formal residues};
\node[ext,below=of b] (e) {Noether bound\\\cite{fleisch}};
\node[res,below=of c] (f) {Transfers\\Proposition~\ref{transferprop}};
\node[res,below=of d] (g) {Cyclic quotient\\Theorem~\ref{cyc}};
\node[res,below=of e] (h) {Weight lattices\\Theorem~\ref{blocks}};
\node[res,below=of f] (i) {Sylow and Nakayama\\Proposition~\ref{brauer}};
\draw[arr](a)--(d);\draw[arr](d)--(g);\draw[arr](e)--(h);
\draw[arr](b.east)--++(3mm,0)|-(h.east);\draw[arr](c)--(f);
\end{tikzpicture}
\end{center}
The Sylow test is independent of the scalar criterion.
Section~\ref{code} reports finite checks used only as diagnostics.

\section{Fixed sets and the integral orbit basis}\label{critproof}
We work first over the residue field $k=\kappa$. The two reductions
used here are different. Reduction of coefficients changes the ring
without changing the orbits. Restriction to a fixed set changes
the tuples on which a count is evaluated.
Reduction of $\inv_m$ gives the entire space of $k$-valued orbit
functions because orbit indicators are an integral basis.
All diagram spaces reduce onto the diagrams with $k$ coefficients
by the same observation for inputs.

\begin{lemma}[Pinned sums]\label{pinned}
For $b\ge3$, evaluating diagrams over $k$ includes every count
of the following form. Some variables are pinned to the external
tuple. The other variables range independently over $X$. Impose
finitely many conditions specifying colors of tuples of at most
$b$ variables, and any equalities or inequalities of variables.
Sum the product of the indicators over the free choices of the
unassigned variables. Conversely every diagram is a linear
combination of such counts.
\end{lemma}
\begin{proof}
Orbit indicators are inputs, as are the constant one, the equality
pair and the equality triple. The last tensor has components
$[x=y=z]$. Joining two copies along one position gives equality
on four variables with coefficient one. Induction gives equality
at any valence, including one using the constant tensor. Thus we
can identify arbitrary occurrences of each variable, keeping one
leg for a pin and summing internal variables by contraction.
Isolated variables simply give a factor $n$. Inequality is one
minus equality. Conversely expand the inputs in orbit indicators
and write out each contraction as a sum. This proves the lemma.
It also proves that diagrams with a given external length form a
unital algebra under pointwise multiplication.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{crit}]
The first assertion implies the second. Given a bijection in the
third assertion, list $X^P$ without repetitions and take the
corresponding list in $X^Q$. The empty case is automatic.
On the first list every pinned count equals the count taken inside
$X^P$, as an element of $k$. Indeed $P$ acts on assignments, and
each orbit not fixed pointwise has cardinality divisible by $p$;
for $p=0$ the assertion is tautological. The same applies to $Q$.
The two reduced counts agree by the bijection. The second assertion
therefore forces equality of the two lists up to $G$, by applying
the indicator of the first orbit. This proves necessity.

Assume the third assertion. For a tuple $u$ choose $P$ a Sylow
$p$-subgroup of its pointwise stabilizer, with $P=1$ in characteristic
zero. To apply the marked-structure idea of
\cite[Lemma~3.6]{BK}, we need rigidity at $p$. We claim that the
automorphism group of the colored set $X^P$
fixing $u$ has order invertible in $k$. Indeed the setwise stabilizer
of $X^P$ inside $G_u$ maps onto this group by the hypothesis.
Its kernel contains $P$, which already accounts for the entire
$p$-part of $|G_u|$. This proves the claim.

If two tuples $u,v$ have equal evaluations on every diagram, reduce
their pinned counts to $X^P,X^Q$ as above using the respective
Sylow subgroups. Count all injective color-preserving maps from
$X^P$ carrying the marked tuple $u$ to the prescribed pins.
This is one of the counts of Lemma~\ref{pinned}: use a variable
per source element, impose all its tuple colors, pairwise
inequalities and the pin constraints. With target $X^P$ the
answer is the nonzero group order just proved. Hence there is
an injection with target $X^Q$ carrying $u$ to $v$. Reversal
gives the opposite cardinality bound. This injection is a
bijection preserving every color, and so extends to an element
of $G$ carrying $u$ to $v$.

The diagram algebra thus separates the finitely many orbits.
For each orbit $O$ and each different orbit $O'$ choose a
separating function, subtract its value on $O'$ and divide by
the nonzero difference of the values on $O,O'$. Multiplying
these normalized functions produces the indicator of $O$.
This proves equality over $k$. Apply Nakayama's lemma
to the finitely generated quotient $\inv_m/D_b(m)$ for each $m$.

We give a second construction to obtain the quantitative assertion.
For each orbit representative $u\in X^m$ fix such a Sylow subgroup
$P_u\le G_u$, put $U_u=X^{P_u}$, and form a single diagram $F_u$.
Its value on a tuple $v$ counts color-preserving maps $U_u\to X$
carrying each entry of $u$ to the corresponding pin in $v$.
Use one variable per element of $U_u$ and impose the color of
every tuple in $U_u^j$ for $1\le j\le b$. No inequality expansion
is needed, since distinct entries are already distinguished by
their ordered pair color. Thus all maps counted are injective.

Modulo the maximal ideal the target reduces to $U_v$ by the
fixed-point count. Consequently $F_u(v)=0$ in $k$ unless
$|U_u|\le |U_v|$. In case of equality any contributing map
would be a bijection and hence extend to $G$. For different
representatives this is impossible. On the diagonal the value
in $k$ is the invertible automorphism count proved above.
Order the representatives by increasing $|U_u|$. The evaluation
matrix is upper triangular modulo the maximal ideal with nonzero
diagonal. Its determinant is therefore a unit in $R$. Since
orbit evaluation identifies $\inv_m$ with a free module with
one coordinate per orbit, the diagrams form the asserted basis.

Writing $d=|U_u|$, we used $\sum_{j=1}^b d^j$ color inputs.
There are $m+\sum_{j=1}^b j d^j$ variable occurrences including
pins. For a variable with $q$ occurrences, equality uses one
input for $q=1,2$ and $q-2$ ternary inputs for $q\ge3$.
This gives the stated bound as $d\le n$. Finally, when
$b\ge\max(3,n)$ the color of the list of all elements of any
nonempty fixed set already enforces the required extension.
This completes Theorem~\ref{crit}.
\end{proof}

\section{Products and small lengths}\label{tiny}
\begin{proof}[Proof of Theorem~\ref{prod}]
If $p>0$ divides $|G|$, choose an element of order $p$ and a
nontrivial orbit $O$ of its cyclic group. Effectivity guarantees
such an orbit of size $p$. 
Restrict invariant tensors to $O^m$, and write them in the
orbit-sum basis of $\langle g\rangle$, where $g$ is the chosen
element. Let $\sigma$ be the sum of the coefficients in that
basis. Two nonempty orbit sums on disjoint sets multiply to
the sum of $p$ distinct orbit sums, one for each possible
relative translation. Thus $\sigma$ maps proper products into
$pR$, whereas
\[
 \sigma\left(\left.\sum_{x\in X}e_x^{\otimes m}\right|_{O^m}\right)=1.
\]
Thus the diagonal tensor is outside the span of all proper products
in every length $m>1$, even if $pR=0$.

If $|G|$ is a unit, apply Fleischmann's theorem \cite{fleisch}
directly over $R$ to the symmetric algebra of $m$ copies of
the free module $R[X]$. Its part of multidegree $(1,\ldots,1)$
is naturally $R[X]^{\otimes m}$. Invariants are generated in
ordinary degree at most $|G|$.
The group preserves each multidegree. Taking multihomogeneous components of each generator
preserves invariance, and each product contributing to this
multidegree uses disjoint subsets. This proves the positive bound.

With only tensors of arity at most two each connected component
of a contraction diagram has at most two free legs. It is a
path, a cycle or an isolated vertex. Its value on its free
legs is invariant. Thus the two operations give the same span
at this bound. 
On an orbit with three distinct labels $x,y,z$, pair the
three-slot equality tensor with
\[
 (e_x-e_y)\otimes(e_x-e_z)\otimes(e_x-e_z).
\]
This pairing is $1$ over any coefficient ring. Each invariant
singleton is constant on the orbit, so each product on two or
more nonempty parts pairs to zero. This excludes an orbit
of size at least three when two positions suffice.

For orbits of size at most two, each two-element permutation
module splits into a trivial and a sign line when two is a unit.
For a nontrivial action of this type the unit-order hypothesis
forces two to be a unit. An invariant word has sign product one.
If the distinct signs are independent, each occurs evenly, so
the word factors into invariant pairs and singletons. If they
are dependent, choose a minimal dependence of distinct signs,
necessarily of size at least three. The corresponding word
is invariant, but the projection of every product of invariant
pairs and singletons to those prescribed lines vanishes.

On any orbit of size at least two a diagonal pair has different
values on equal and unequal entries, whereas singleton products
are constant there. For the trivial action the singleton basis
generates every word. This completes Theorem~\ref{prod}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cyclic}]
A color-preserving map between two fixed sets in particular
respects all orbit and pair colors. Write $G=\langle g\rangle$.
For each source element $x$ with orbit length $d_x$, the prescribed
image determines a congruence $a\equiv a_x\bmod d_x$ for the
exponent of $g$. Each pair of congruences is compatible by the pair
color. For each prime dividing some modulus take the condition
with highest valuation at that prime. It implies all the other
conditions at that prime. The Chinese remainder theorem gives
one exponent carrying all the elements as required. Apply
Theorem~\ref{crit}.
\end{proof}

\subsection{The regular representation over a valuation ring}
The obstruction to products is already visible for every
nontrivial group $G$ and every prime dividing $|G|$. On the
regular invariant module in positive length take the functional
summing the coefficients in the orbit-sum basis. Every product
on two nonempty parts has value divisible by $|G|$, by the
relative translation argument. A single orbit sum has value one.
Consequently for a fixed nontrivial finite group and a discrete
valuation ring, uniform bounds by disjoint products for the
regular lattice exist exactly when the group order is a unit.
The positive direction follows from \cite{fleisch}, by taking
the multilinear component on any number of copies.

Indeed in the regular action the two independent translates
of the two labelled tuples have $\lvert G\rvert$ orbits under
simultaneous left translation. Each occurs once.

\section{Subset norms and exact supports}\label{cyclicproof}
Throughout this section let $G=C_p$, written additively, with
coefficients in $\Z$ and $m>p$. Put $N=m-1$. Identify each orbit of $G$ on $G^m$ by translating
its last coordinate to zero. The remaining coordinates identify
its orbit sum with a basis vector of the group ring
\[
 R_N=\Z[x_1,\ldots,x_N]/(x_i^p-1:1\le i\le N).
\]
This identification is additive. For nonempty $S\subseteq[N]$
put $x_S=\prod_{i\in S}x_i$ and $N_S=\sum_{a=0}^{p-1}x_S^a$.
The product of two orbit sums on $S$ and its complement in
$[m]$ has an independent relative translation on $S$. It thus
corresponds to a monomial multiple of $N_S$. All these multiples
occur by prescribing the labels before the relative translation.
Consequently the quotient group in Theorem~\ref{cyc} is the additive group of
\[
                          A_N=R_N/(N_S:S\ne\varnothing).
\]

\begin{lemma}\label{exactexp}
If $N\ge p$ then $pA_N=0$ and the augmentation induces a
surjection $A_N\to\F_p$.
\end{lemma}
\begin{proof}
Over any field of characteristic different from $p$, including
characteristic zero, extend scalars to split the $p$th roots
of unity. The group ring is a product of fields, indexed by
tuples of such roots. Among $N+1$ partial products, including
the empty product, two coincide. The intervening nonempty
subset has norm $p$ there. Thus the quotient vanishes over all
these fields. Being finitely generated over $\Z$, $A_N$ is a
finite $p$-group additively. It is nonzero by augmentation
modulo $p$. It is a local ring, since modulo $p$ all $y_i=x_i-1$
are nilpotent and $p$ is nilpotent already in $A_N$.

For nonempty $S$ inclusion--exclusion in this ring gives
\begin{equation}\label{ie}
 \sum_{a=0}^{p-1}\prod_{i\in S}(x_i^a-1)=(-1)^{|S|}p .
\end{equation}
Extract $\prod_{i\in S}y_i$ on the left. When $|S|=p-1$
the remaining factor reduces modulo the maximal ideal to
$\sum_{a=1}^{p-1}a^{p-1}=-1$ and is a unit. Thus every product
of $p-1$ distinct $y_i$ lies in $pA_N$. Now use \eqref{ie} with
$|S|=p$. Its left side belongs to $p$ times the maximal ideal,
so $p=pz$ for some $z$ in that ideal. Since $1-z$ is a unit,
$p=0$ in $A_N$.
\end{proof}

The identity $x_i^p-1=(x_i-1)^p$ in characteristic $p$ shows that the singleton norms reduce to $y_i^{p-1}$. For $p=2$ this
proves the claim. Assume $p$ is odd. In each factor use the
truncated substitution $x_i=\exp(z_i)$ modulo $z_i^{p-1}$.
All needed factorials are units and $y_i=z_i$ times a unit,
so this is an invertible change of coordinates. The identity
$x_i^a=\exp(az_i)$ holds to this precision by the binomial
theorem. The products on the left of \eqref{ie}, as $S$ varies,
generate the same ideal as the norms, by triangular inversion
over $\F_p$. For $d>0$ the sum of $a^d$ over $\F_p$ is $-1$ when
$p-1$ divides $d$ and zero otherwise, by summing a geometric
progression over the cyclic multiplicative group. Consequently,
up to sign the
generators are
\[
 g_S=\sum_{\substack{1\le j_i\le p-2\ (i\in S)\\
                     \sum j_i\equiv0\bmod(p-1)}}
                    \prod_{i\in S}\frac{z_i^{j_i}}{j_i!}.
\]
Every term has support exactly $S$. Multiplication by a monomial
preserves this property with the union of the supports, except
for terms which vanish. Thus the quotient splits additively by
exact support. Supports of size at least $p-1$ vanish by the
unit calculation in Lemma~\ref{exactexp}.

For a support of size $t$ relabel its elements $1,\ldots,t$ and
remove one factor of every variable. Exponents in each coordinate
then range from $0$ to $p-3$.
For a relation $g_S$ use one factor on each missing variable to
reach the full support. All its other multiples with this support
are obtained by subsequent multiplication. Thus the dimension is
\begin{equation}\label{support}
 a_{p,t}=\dim_{\F_p}
 \frac{\F_p[z_1,\ldots,z_t]}
 {(z_i^{p-2},\ g_S/\prod_{i\in S}z_i:
                     \varnothing\ne S\subseteq[t])}.
\end{equation}
For $p=2$ define $a_{2,0}=1$ separately. For odd $p$
at $t=0$ the ring is the ground field. There are $\binom{N}{t}$
choices of support. This gives the formula for $d_p(m)$.

\subsection{The last support}
For $p=3$ the only remaining nonempty support has dimension one.
Take $p\ge5$ and $t=p-2$. We claim that the ideal in
\eqref{support} equals the ideal
\[
 J=(z_1+\cdots+z_t,\ z_i^2-z_t^2\ (1\le i<t)).
\]
First compute the dimension of the homogeneous quotient by $J$.
Modulo the quadratic differences the ring is free over $\F_p[z_t]$
with basis the squarefree monomials in the other variables, by
successive monic division. After inverting $z_t$ it is a product
of rings indexed by $z_i=\pm z_t$. On every component the sum
of all variables is a unit, since the sum of $t$ signs is odd
of absolute value at most $t<p$. It is therefore a nonzero
divisor before inverting $z_t$. Multiplication by this linear
form gives the Hilbert series of the quotient as
$(1+s)^{t-1}$ in the degree variable $s$. In particular every
form of degree at least $t$ is zero there.

The relation for the full support has lowest term
$\sum_i z_i/2$. For a support omitting just $i$ the lowest
term is
\[
 \frac18\Big(\sum_{j\ne i}z_j\Big)^2+
 \frac1{24}\sum_{j\ne i}z_j^2 .
\]
Modulo the linear form this is $(2z_i^2+\sum_j z_j^2)/24$.
Subtracting gives all the quadratic differences. Thus the
associated graded quotient by the ideal of \eqref{support},
for the filtration by powers of the variable ideal, is a quotient
of the ring modulo $J$. This bounds its dimension above by $2^{t-1}$.

This use of the associated graded preserves total dimension
because the truncations imply nilpotence of the variable ideal.

For the reverse inclusion work modulo $J$. The truncations
$z_i^{p-2}$ vanish. For a support $S$ of size $s$ only the
terms of total degree $p-1$ before division by the variables
can survive, since $2(p-1)-s\ge t$. Singletons give zero directly.
Write $h=t-s$ for $s\ge2$. The remaining relation is the
coefficient of $u^{h+1}$ in
\[
 \prod_{i\in S}\frac{\exp(uz_i)-1}{uz_i}
 =
 \exp\Big(-\frac u2\sum_{i\notin S}z_i\Big)
       \phi(uz_t)^s,\qquad
 \phi(x)=\frac{\exp(x/2)-\exp(-x/2)}x .
\]
Indeed $\phi$ is even. The equality is needed only through
degree $h+1\le p-3$, where all coefficients involved are
defined modulo $p$. Since $s=p-h-2$ and $\phi(0)=1$, replace
$\phi^s$ by $\phi^{-h-2}$ to this precision by Frobenius.

To prove vanishing we may check just the signs of the $h$
omitted variables, with an independent symbol $w$ for the
common square root of their squares. The ring obtained by
imposing $z_i^2=w^2$ on these variables is free over $\F_p[w]$
and injects into the product of its sign specializations after
inverting $w$. Substitution $w=z_t$ is made only after this
identity is proved. With sign sum $a$, the required coefficient
is $w^{h+1}$ times
\[
 [x^{h+1}]\Big(\frac{x}{\exp(x)-1}\Big)^{h+2}
                  \exp(kx),\qquad k=(h+2-a)/2 .
\]
Over $\Q$, the substitution $v=\exp(x)-1$ has
$dv=(1+v)\,dx$. The coefficient is therefore
\[
 \operatorname{Res}_{x=0}\frac{\exp(kx)\,dx}{(\exp(x)-1)^{h+2}}
 =\operatorname{Res}_{v=0}\frac{(1+v)^{k-1}\,dv}{v^{h+2}}
 =[v^{h+1}](1+v)^{k-1}=0,
\]
because
$1\le k\le h+1$. The finite coefficient uses factorials only
through $(h+2)!$, hence reduces modulo $p$. This proves vanishing in the ring modulo $J$.
Thus the support ideal lies in $J$ and its quotient has
dimension at least $2^{t-1}$. Equality of dimensions now
gives equality of ideals and $a_{p,p-2}=2^{p-3}$.

Finally $a_{5,1}=3$. For $p=5,t=2$, besides the two cubes
there is just one quadratic relation, a nonzero scalar multiple
of $2z_1^2+3z_1z_2+2z_2^2$. Its two linear multiples modulo the
cubes span dimension one because $9-4=0$ in $\F_5$. Its multiple
by $z_1z_2$ spans the last degree. This removes $1+1+1$ of nine
monomials, giving $a_{5,2}=6$ and completing Theorem~\ref{cyc}.

\section{Blowups and the Tate ring}\label{geometry}
Fix a finite Galois extension $L/k$ with group $G$, where
$k$ is finite or a number field. Suppose the finite $G$-set $X$
occurs as the geometric points of a reduced closed subscheme of
the projective plane split by $L$. For $X=G$ choose a primitive
generator of $L$ and its closed point on the affine line inside
the plane. For arbitrary $X$ over a number field one can do this
for each orbit $G/H$ using $L^H$ in place of $L$. Translations
keep the finitely many geometric points disjoint since the field
is infinite.

Blow up these centers to obtain $Y$. We justify the cohomology
description integrally. First take coefficients $A=\Z/\ell^a\Z$
for $a\ge1$, with $\ell$ invertible in $k$, and work geometrically.
For the blowup map $f$, proper base change \cite{pbc} computes
the stalks of $R^jf_*A$ on the fibers. These fibers are points
away from the centers and projective lines at the centers.
Using the cohomology of projective space, we get
\[
 R^0f_* A=A,\qquad R^2f_* A=\bigoplus_{x\in X} A_x(-1),
\]
with the other sheaves zero. Here $A_x$ is a skyscraper sheaf.
The only possible differential from the exceptional term of
the Leray spectral sequence has target $H^3(\mathbf P^2,A)=0$.
Each exceptional divisor $E_x$ restricts to degree $-1$ on its
own line, by the tautological normal bundle of the exceptional
divisor, and to zero on every other line. This splits the
degree-two extension integrally after twisting. The pullback
$h$ of a line has zero intersection with each exceptional
divisor, and $h^2$ has degree one. Thus the twisted even basis is
\[
 1,\quad h,\quad ([E_x])_{x\in X},\quad h^2,
\]
and the degree-two form is $\langle1\rangle\perp(-I_X)$,
where $I_X$ denotes the identity matrix on the exceptional
basis. All classes transform equivariantly.

For a product projection with fiber $Y_{\bar k}$, proper base
change makes the higher direct images constant, with basis
given by these classes. The cup-product map from a sum of
shifted constant sheaves to the derived direct image, one
summand per class with its corresponding Tate twist, is an
isomorphism on cohomology stalks and hence a quasi-isomorphism.
Induction gives the external word basis on every power. The
descriptions commute with reduction of the coefficients and
these free groups have surjective transition maps. Taking
inverse limits gives the integral K\"unneth decomposition.

Over a finite extension of $k$ restrict the action to its
image in $G$. Each orbit sum of basis words is algebraic:
the word is represented by a product over its stabilizer
field, and transfer from that field gives the sum exactly
once. Indeed every exceptional divisor in the word is indexed
by a point fixed by the stabilizer and is defined over the
corresponding fixed field. No division by the stabilizer order
occurs. This proves integral Tate in all powers and codimensions
at every prime invertible in $k$.

The sign in the exceptional pairing is a unit. The other
cohomology directions are trivial and split off. When computing
diagrams with only exceptional outputs, decompose every internal
edge into the exceptional term and the trivial terms, and expand
each vertex in the constant directions. This gives only diagrams
of at most the same input length in $R[X]$, times scalars.
In the converse direction extra constant factors cost at most
one slot each. Thus the bounds really agree.

In particular the same argument with the image of the absolute
Galois group works over arbitrary extensions of $k$.
The argument with constant factors uses the direct orthogonal
sum of the exceptional subgroup and the span of $1,h,h^2$.
On the latter the unit and top class pair to one.

\begin{proof}[Proof of Theorem~\ref{geo}]
Take $X=G=C_p$ and $\ell=p$. Integral Tate surjectivity has
just been proved.
For $m\ge2$ every word with a trivial slot factors off that slot
after orbit summation. Project to the summand with an exceptional
class at each position. A product of pullbacks contributing there
has degree two from exactly one input at each position, since
all cohomology is even. All other inputs contribute degree zero
at that position. The integral projections to these components
commute with Galois. Thus the projected image of products from
proper subsets is exactly $\prp_m$ in the regular module.
This proves the quotient assertion of Theorem~\ref{geo} using
Theorem~\ref{cyc} and flat base change to $\Z_p$.

Indeed, for each assignment of the surviving degree-two
positions to input factors the corresponding projection is a
product of invariant tensors on a partition of $[m]$. Since
each input misses at least one position, at least two of these
parts are nonempty. Conversely, tensor products on any proper
partition are pullback products. The orbit basis is unchanged
under extension from $\Z$ to $\Z_p$.

Corollary~\ref{cyclic} gives the ternary upper bound. A direct
construction explains why no prime is lost.
For a general finite group $G$ use the exceptional basis $e_g$
and the negative intersection form as contraction. The tensors
\[
 \sum_g e_g,\qquad
 \sum_g e_g\otimes e_{g a},\qquad
 \sum_g e_g\otimes e_g\otimes e_g\qquad(a\in G)
\]
are all algebraic over $k$ by transfer. Contracting a leg of
the third tensor with a labelled leg copies its label into two
new legs. Repeated copying followed by independent right
translations with the second tensor produces every orbit sum,
with no division. These contractions are realized by intersection
and pushforward. If only tensors with at most two legs are used,
each connected diagram is a path or a cycle and hence has at
most two external legs. Its value is a product of invariants on
at most two positions. Theorem~\ref{cyc} precludes this for
$m>\max(p,2)$, completing Theorem~\ref{geo}.

\end{proof}

For a finite base field the same orbit-sum calculation applies
whenever one has the specified disjoint centers in the plane.
The acting group is then cyclic, so Corollary~\ref{cyclic} gives
a uniform ternary bound, including at primes dividing the
permutation order and different from the characteristic.

\section{An unbounded gap in contraction length}\label{surfaces}
\begin{proof}[Proof of Theorem~\ref{gap}]
A color-preserving permutation of $X$ is determined by the
image of the identity of the regular orbit. Send this image
back to the identity by the action of $G$. The color of
the pair consisting of the identity and any point forces that
point to be fixed. Theorems~\ref{crit} and~\ref{prod} give
length three over any characteristic-zero field, by the same
argument with $p=0$.

At $p$ the central $C_p$ fixes the whole natural orbit and
nothing else. On that orbit every permutation preserves colors
of length at most $s-2$: an odd permutation can be corrected
on two unused letters when considering a single tuple. It
does not extend to $G$ on the whole orbit. This proves the
lower bound. For $b=s-1$ fixed sets of nontrivial subgroups
are contained in the natural orbit. A color-preserving bijection
with source of size at most $s-1$ extends by listing that source.
On the full natural orbit its values on $s-1$ entries already
determine the last, so it extends there too. The full $X$ is
handled by the regular orbit argument. Theorem~\ref{crit}
proves the upper bound.

For completeness the group in the example occurs over a number
field. Embed it in $S_d$ by its regular action with $d=|G|$.
Choose a monic integral polynomial whose squarefree reductions
at three large distinct primes have factorization types
$(d)$, $(d-1,1)$ and $(2,1^{d-2})$. This is possible by
existence of finite fields and the Chinese remainder theorem.
Frobenius on the distinct roots gives these cycle types in
the Galois group. The first two imply double transitivity, and
conjugating the transposition gives all transpositions. Take
$k$ to be the fixed field of the embedded $G$ in this splitting field.

Indeed, the $d$-cycle supplies transitivity, and the
$(d-1)$-cycle lies in a point stabilizer and is transitive
on the remaining letters. Realize $X$ by disjoint centers as
in Section~\ref{geometry}. The preceding basis calculation
transports both length bounds and proves integral Tate
surjectivity over all finite extensions. This completes
Theorem~\ref{gap}.
\end{proof}

\section{Integral weights and the role of four positions}\label{weightsec}
Write $\Lambda$ for the group of weights. Split any plane whose
two homogeneous lines already split the lattice. A plane of just
one weight can be split using any basis. In a remaining plane
choose a primitive letter $v_i$ of weight $\lambda_i$ and
complete it to a basis $v_i,z_i$. A primitive generator of
the other line, of weight $\lambda_i+\alpha$, has its second
coefficient a nonunit, so its first coefficient is a unit.
After rescaling this generator and $z_i$ by units we have
\[
                   u_i=v_i+q_i z_i,\qquad q_i=\pi^{e_i},\quad e_i>0,
\]
where $\pi$ is a uniformiser. Call $\alpha$ the difference.
In a direct summand obtained by choosing one line or plane per
position, the weight-zero condition fixes the number of $u$
letters separately for each difference. In fact the total weight
is a fixed offset (take all initial $v_i$ and the chosen single lines) plus the sum of these numbers times the
differences, which are independent by hypothesis. If no solution
is possible the summand contributes zero. The saturated lattice
for a solution is the product of the saturated lattices for
its separate differences. Each is a direct summand of a free
module over the valuation ring, so their product is saturated
and has the desired rational span.

For one difference, order the $k$ positions by decreasing $e_i$.
For $i<j$ form the integral bracket
\[
  [ij]=(u_i v_j-v_i u_j)/q_j=(q_i/q_j)z_i v_j-v_i z_j .
\]
It has weight $\lambda_i+\lambda_j+\alpha$. For the rational
space with exactly $r$ letters $u$, an integral basis of the
intersection is obtained as follows. Choose $j\le\min(r,k-r)$
right endpoints so that in each prefix at most half the positions
are chosen. Match each to the most recent unused earlier position.
Place brackets on the resulting pairs. On the unmatched positions
put $u$ on the first $r-j$ and $v$ on the rest. Modulo $\pi$
each word has exactly $j$ letters $z$ in each term. The greatest
increasing list of their positions in lexicographic order is the
chosen endpoint list, with unit coefficient. Replacing any right endpoint by its matched earlier
position strictly decreases the sorted list. Consequently, within
each fixed $j$ the indicated leading coefficients form a triangular
minor with unit diagonal up to signs. Different $j$ use disjoint
monomial supports. Thus these reductions are independent. The number of lists is
$\binom kj-\binom k{j-1}$, by reflecting the first prefix
having an excess of chosen positions in an inadmissible list.
Summing over $j$ gives $\binom kr$, with the binomial at $-1$
taken as zero. This is the rational dimension. The unit minor
therefore proves the basis assertion.

Let $\mathcal D$ be the finite alphabet consisting of weights of
single letters with cost one, and weights of allowed brackets
with cost two. We distinguish letters of different costs
even when their weights coincide. Repetitions are allowed. Call a nonempty multiset
minimal if its sum is zero with no proper nonempty zero subsum.
Set
\begin{equation}\label{bound}
 B=\max\bigl(\{1\}\cup
     \{\textstyle\sum_{\delta\in M}\mathrm{cost}(\delta):
                                  M\text{ minimal in }\mathcal D\}\bigr).
\end{equation}
Finiteness follows from Dickson's lemma, since the multiplicity
vectors of minimal multisets form an antichain. To see the needed
case directly, from an infinite sequence of nonnegative vectors
extract a nondecreasing subsequence in each coordinate successively.
There would be a comparable pair. Every zero-sum word factors by
successive removal of minimal submultisets. Applying this to the
singletons and brackets just constructed gives the bound.

For the two types in Theorem~\ref{blocks}, all letter and bracket weights are
$0,\pm1$. Minimal sums have cost at most four. For sharpness,
take two planes of type $(0,1)$ at level two and two of type
$(-1,0)$ at level one. The tensor $[12][34]$ has unit
coefficient at $v_1z_2v_3z_4$. In a proper product the specified
two $z$ letters must come from brackets modulo $\pi$, since
singleton letters reduce to $v$. Two brackets already use all four positions.
In a proper product each must therefore be neutral on its own.
A bracket on the first two positions has weight $1$, and one
on the last two has weight $-1$. Hence the second position
is paired with one of the last two.
If that pair is $[2i]$, then
$q_2/q_i=\pi^2/\pi=\pi$. Its $z_2$ coefficient is divisible by $\pi$. Hence the displayed
tensor cannot be such a sum.

Finally suppose $|J|$ is a unit. For a fixed finite set of slots
form the symmetric algebra on the direct sum of all short
weight-zero modules for nonempty subsets of size at most $B$.
Grade a generator by the indicator vector of its subset.
The multilinear part maps onto the desired full module by
multiplication. This equivariant surjection remains surjective
on invariants by averaging. By Fleischmann's theorem
\cite{fleisch}, invariants of the symmetric algebra are generated
in ordinary polynomial degree at most $|J|$. The module of
generators is finite free and one may divide the acting group
by the kernel. Taking multigraded components of the generators
preserves invariance. In a product of total multidegree all ones,
these components use disjoint positions, each on at most
$B|J|$ slots. Multiplying within each component proves the final
assertion of Theorem~\ref{blocks}.

\section{Transfer, contractions and scalar tests}\label{transfer}
Let $R$ be a discrete valuation ring of characteristic zero,
$J$ a finite group of order $h$, and $M$ a free $R$-lattice
with a $J$-action. Write $M^\vee=\operatorname{Hom}_R(M,R)$
with its contragredient action and $N(x)=\sum_{g\in J}gx$.
For the tensor assertion let $A$ be a nonempty finite set of
positions. Suppose given finite free $J$-lattices $M(C)$ on its
nonempty subsets, with associative equivariant multiplication
on disjoint subsets, compatible with their ordering. The dual
will be taken on the entire lattice $M=M(A)$.

\begin{prop}[Scalar criterion and realization]\label{transferprop}
One has
\[
 NM=\{y\in M^J:\ \lambda(y)\in hR
                     \text{ for all }\lambda\in(M^\vee)^J\}.
\]
Let $B\ge1$. Suppose $M=M(A)$ is generated by disjoint products from
lattices $M(C)$ for $|C|\le B$. Use the auxiliary regular lattice
$R[J]$ with its orthonormal basis $e_g$ and allow contraction on
these auxiliary legs. Every element of $NM$ can then be obtained
from the tensors
\[
   \sum_g e_g,\qquad \sum_g e_g^{\otimes3},\qquad
   \sum_g gx\otimes e_g\quad (x\in M(C),\ |C|\le B).
\]
Conversely a connected tree built from these tensors by contracting
auxiliary legs, with none left over and with the ordinary
subsets partitioning $A$, has value in $NM$.
The number of positions per tensor is at most $\max(3,B+1)$.
\end{prop}
\begin{proof}
For invariant $\lambda$ we have
$\lambda(Nx)=\sum_{g\in J}\lambda(gx)=h\lambda(x)$,
so $NM$ satisfies all the divisibilities. Let $P=N/h$ over
the fraction field. An invariant functional evaluates on
$Px$ just as on $x$. Conversely, for $y$ satisfying
the stated divisibilities, the rule $\lambda\mapsto\lambda(y)/h$
is integral on $(M^\vee)^J$. This is a saturated submodule and
therefore a direct summand over $R$. Extend the rule to $M^\vee$,
so that it is evaluation at some $x\in M$. Then $Px=y/h$ because
invariant functionals separate the rational invariant subspace,
by composing rational functionals with $P$ and clearing denominators.
Thus $Nx=y$.

For a product of $s$ short tensors use the last displayed family
on each part. Connect their $s$ auxiliary legs with a tree of
ternary diagonals, using the unary tensor for $s=1$ and direct
contraction for $s=2$. The common label must be the same at every
vertex, so the result is precisely the transfer of the product.
Linearity gives the claim, and the same label calculation proves
the converse.
\end{proof}

For a finite Galois splitting extension $L/k$ the auxiliary object
is the degree-zero cohomology of $\operatorname{Spec} L$. Its
diagonal and trace pairing are algebraic. A cycle over $L$ on a
short product gives the last tensor on adjoining this auxiliary
factor, by viewing the cycle over $k$ on that product times
$\operatorname{Spec} L$. The proposition thus gives a geometric
construction when the short lattices have algebraic representatives.
It determines precisely the subgroup obtainable by these transfers,
even in residue characteristic dividing $h$. For instance it
recovers every regular orbit sum in Theorem~\ref{geo}. A trivial
summand $M=R$ instead has $NM=hR$ and can require separate input.

\begin{prop}[Finite tests for additional generators]\label{brauer}
For every subgroup $P\le J$ let $C(P)\subset M^P$ be an
$R$-submodule stable under restrictions, conjugation and
transfers between the indicated subgroups. Suppose the residue
characteristic is $p>0$. Then $C(H)=M^H$ for every $H\le J$ if
and only if for each $p$-subgroup $P$, including $1$, $C(P)$
surjects onto
\[
 M^P\Big/\Big(\pi M^P+\sum_{Q<P}\operatorname{Tr}_Q^P M^Q\Big),
 \qquad \operatorname{Tr}_Q^P x=\sum_{g\in P/Q}gx .
\]
Here $\pi$ is any uniformiser. If $M$ has a $P$-permuted
basis, the quotient has basis the images of the basis elements
fixed separately by $P$.
\end{prop}
\begin{proof}
Induct on the order of $P$. The proper transfers are already in
$C(P)$ by induction. The spanning test and Nakayama's lemma
give equality. For an arbitrary $H$ restrict to a Sylow
$p$-subgroup and transfer back, multiplying by a unit. The
converse is direct. For a permutation basis, nontrivial orbit
sums are transfers from stabilizers, whereas the coefficient
of a fixed basis element in a proper transfer is divisible by
the index, hence by $\pi$.
\end{proof}

\section{Limitations and open questions}
The last assertion of Proposition~\ref{brauer} is the elementary permutation case of the Brauer quotient.
The test is finite for a fixed lattice. Uniformity in the number
of positions needs more structure, as Theorem~\ref{cyc} shows.
In particular a nonzero class modulo products cannot by itself
disprove the integral Tate conjecture. For a Hodge problem with
glued weight planes the analogous question is whether the short
balanced tensors of Theorem~\ref{blocks} have algebraic
representatives. The weight computation alone cannot supply them.

The bound on the number of input tensors in Theorem~\ref{crit}
has slope one in the output length. We have not optimized its
constant term as a function of the permutation degree.
For cyclic descent it would also be useful to compute all support
dimensions in closed form for variable $p$.

\section{Code and reproducibility}
\label{code}
The proofs require no numerical input. For independent
finite checks of \eqref{support} the Python program
\texttt{support.py} works in exponential coordinates and uses
sparse elimination. The program \texttt{support.cu} uses the
original $y_i$ coordinates. For each nonempty subset it takes
$\sum_{a=1}^{p-1}\prod_{i\in S}((1+y_i)^a-1)$, removes one
variable per occupied position, and evaluates all truncated
monomial multiples by binomial coefficients. Its CUDA kernel
generates the matrix, and the host computes the rank modulo $p$.
All binomial coefficients are at most 20, with at most five
factors and six summands, so signed 32-bit arithmetic suffices.
The largest matrix has $96\,875$ rows and $3\,125$ columns,
processed in batches of $1\,024$ rows.
Both implementations give the following coefficients in order
from $t=0$ to $t=p-2$.
\[
\begin{array}{c|rrrrrr}
 p&a_{p,0}&a_{p,1}&a_{p,2}&a_{p,3}&a_{p,4}&a_{p,5}\\ \hline
 2&1\\
 3&1&1\\
 5&1&3&6&4\\
 7&1&5&20&48&48&16
\end{array}
\]
The programs, logs and exact build commands accompany the source.
The device run used an NVIDIA GeForce RTX 3050 Laptop GPU and
CUDA 12.9. The selected primes are fixed inputs. There is no
prime generation or probabilistic rank step.

The device figures refer to the archived run. The separate program
\texttt{orbits.py} computes Smith forms directly over the integers
using \texttt{python-flint} 0.9.0, for $p=2$ and $3\le m\le7$,
and for $p=3$ and $4\le m\le5$. It bypasses the change of coordinates.
The companion file
\texttt{colors.py} checks the fixed-set obstruction by direct
permutation enumeration on the natural part for $5\le s\le8$.
It also tests simultaneous extension from two cyclic
orbits of lengths four and six, and small integral sums for
the product obstruction. The calculations require only the
Python standard library. They do not constitute a test for
algebraicity of general cycles.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908675}{10.5281/zenodo.25908675}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}